\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{url}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\qb}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}}

\newcommand{\Bint}{\mathcal{B}}
\newcommand{\Aint}{\mathcal{A}}

\begin{document}

\hypersetup{pdftitle={Irrationality exponents of Ramanujan's sigma(1/b) and of the mock theta value f(1/b)},
pdfauthor={Shawn Krisman}}

\title[Irrationality exponents of $\sigma(1/b)$ and $f(1/b)$]{Cyclotomic content of $q$-Pad\'e approximants and
the irrationality exponents of Ramanujan's $\sigma(1/b)$ and of the mock theta value $f(1/b)$}

\author{Shawn Krisman}


\begin{abstract}
Let $\sigma(q)=\sum_{n\ge0}q^{n(n+1)/2}/(-q;q)_n$ be the function of Ramanujan studied by Andrews, Dyson and
Hickerson, and let $f(q)=\sum_{n\ge0}q^{n^2}/(-q;q)_n^2$ be Ramanujan's third-order mock theta function. We prove
that for every integer $b\ge2$ the irrationality exponents satisfy $\mu(\sigma(1/b))\le2.8420351911\ldots$ and
$\mu(f(1/b))\le3$. As far as we know, the previous bounds were about $16$, from a general theorem of Amou,
Matala-aho and V\"a\"an\"anen, and $7/2$, due to Matala-aho. Both proofs use explicit accelerated Pad\'e
approximants whose numerators and denominators share a large product of cyclotomic polynomials $\Phi_d(q)$ with $d$
even. For $f$ the common factor comes from a window property of the Pad\'e coefficients and saves $n^2/6$ powers of
$b$. For $\sigma$ we use the representation $\sigma(q)=1+qG(-q)$, $G(z)=\sum_{n\ge0}(q;q)_nz^n$, and explicit Pad\'e
approximants of $G$; the common factor is forced by a congruence modulo powers of $\Phi_d$, and its size depends on
the acceleration parameter. Optimising this parameter gives the constant $(41/8)/(3/2+C)$ with
$C=\pi^{-2}\bigl(85/36+\tfrac{9}{16}(\psi'(13/4)+\psi'(7/4))\bigr)$. Without the common factors the same
approximants give only $7/2$ and $2+\sqrt2$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

The \emph{irrationality exponent} $\mu(\xi)$ of a real number $\xi$ is the supremum of the real numbers $\mu$ for
which $0<|\xi-h/k|<k^{-\mu}$ has infinitely many solutions $h/k\in\QQ$. Every irrational number has $\mu\ge2$, with
equality for almost all real numbers.

We study two $q$-series of Ramanujan at $q=1/b$. The first is
\[
\sigma(q)=\sum_{n\ge0}\frac{q^{n(n+1)/2}}{(-q;q)_n},\qquad\text{so}\qquad
\sigma(1/b)=\sum_{n\ge0}\frac{1}{\prod_{k=1}^n(b^k+1)} ,
\]
the function from the lost notebook whose coefficients were studied by Andrews, Dyson and Hickerson \cite{ADH88}
and Cohen \cite{Coh88}. The second is the third-order mock theta function \cite{Wat36}
\[
f(q)=\sum_{n\ge0}\frac{q^{n^2}}{(-q;q)_n^2},\qquad\text{so}\qquad
f(1/b)=\sum_{n\ge0}\frac{b^n}{\prod_{k=1}^n(b^k+1)^2} .
\]
Here $(x;q)_n=\prod_{i=0}^{n-1}(1-xq^i)$.

\begin{theorem}\label{thm:sigma}
For every integer $b\ge2$ the number $\sigma(1/b)$ is irrational and
\[
\mu\bigl(\sigma(1/b)\bigr)\le\frac{41/8}{3/2+C_*}=2.8420351911735514476\ldots,
\]
where
\[
C_*=\frac1{\pi^2}\Bigl(\frac{85}{36}+\frac9{16}\bigl(\psi'(\tfrac{13}4)+\psi'(\tfrac74)\bigr)\Bigr)
=0.3032852006606\ldots
\]
and $\psi'$ is the trigamma function.
\end{theorem}

\begin{theorem}\label{thm:f}
For every integer $b\ge2$ the number $f(1/b)$ is irrational and $\mu\bigl(f(1/b)\bigr)\le3$.
\end{theorem}

\subsection*{Previous results}
Diophantine approximation of the values of third-order mock theta functions was studied by Matala-aho and
V\"a\"an\"anen \cite{MV00}; irrationality of $f(\pm1/b)$ is also proved by Mingarelli \cite{Min07}. Matala-aho \cite[Thm.~1 and Cor.~1, case (ii)]{MA08} proved that
$\sum_{l\ge0}d^l/\prod_{j=1}^l(1+d^jr+d^{2j}s)$ has irrationality measure $7/2$ when $r^2\le4s$ and $d$ is an integer; with $d=b$, $r=2$,
$s=1$ this is $f(1/b)$, so $\mu(f(1/b))\le7/2$. For $\sigma(1/b)$ the general theorem of Amou, Matala-aho and
V\"a\"an\"anen \cite[Thm.~5.1, Cor.~5.2]{AMV07} (with $a(z)=1+z$, $s=m=1$, at the point $1$) gives a linear
independence measure for $1,\sigma(1/b)$. Their simplified bound \cite[(5.6)]{AMV07} gives $\mu\le18.52$; our
evaluation of their exact exponent \cite[(5.2)--(5.3)]{AMV07} gives $\mu\le16.78$ at their parameter $\delta=1/2$,
and $\mu\le15.79$ at the best $\delta\approx0.39$ (\path{anc/scripts/amv_omega.py}). We found no better bound for
either number. Koizumi and Yokoi \cite{KY26} recently obtained irrationality measures for other $q$-series at
$1/x$ (for example $18/7$ for $\sum x^{-n(n+1)/2}$); they also remove common cyclotomic factors from their
approximants.

\subsection*{Method}
Both proofs follow the classical pattern: explicit Pad\'e approximants of a $q$-series in an auxiliary variable $z$,
accelerated by iterating a $q$-difference equation, give integer linear forms $\Bint\xi-\Aint$. The new point is
that the polynomials in $\ZZ[q]$ behind $\Bint$ and $\Aint$ have a large common factor
$\prod_{d\ \mathrm{even}}\Phi_d(q)^{N_d}$; dividing it out lowers the height without changing the linear form.
\begin{itemize}
\item For $f$ we use Matala-aho's approximants, which we re-derive. Every Pad\'e coefficient contains a product
$\prod(1+q^i)$ over a window of at least $n$ consecutive exponents $i$ (Lemma~\ref{lem:window}). This forces
$N_d=\lfloor n/d\rfloor$ and saves $n^2/6$ powers of $b$, which lowers Matala-aho's height exponent from $5/2$ to
$7/3$.
\item For $\sigma$ we write $\sigma(q)=1+qG(-q)$ with $G(z)=\sum_n(q;q)_nz^n$ (Lemma~\ref{lem:rep}), construct
diagonal Pad\'e approximants of $G$ with a closed-form remainder (Proposition~\ref{prop:padeG}), and accelerate
$k=\lfloor\kappa M\rfloor$ times. A congruence modulo $\Phi_d^N$ (Lemma~\ref{lem:Cprime}) shows that the common
factor has exponent at least (numerically, exactly) $N_d=\min(\lfloor(M+1)/d\rfloor+\lfloor M/d\rfloor,\nu_d(k))$, where $\nu_d(k)$ counts the
$i\le k$ with $\Phi_d\mid1+q^i$. Its size is $C(\kappa)M^2\log b$ with an explicit $C(\kappa)$
(Lemma~\ref{lem:contentsize}), and $\kappa=3/2$ is optimal.
\end{itemize}

\subsection*{Control}
If the common factors are not divided out, the same approximants give exactly
$1+(5/2)/1=7/2$ for $f$, which is Matala-aho's bound, and $\min_\kappa(1+2\kappa+\kappa^2/2)/\kappa=2+\sqrt2$ for
$\sigma$, at $\kappa=\sqrt2$. Against a planted rational number (a truncation of the series) the same integers fail
at the decay hypothesis, and for odd $d$ the congruence argument fails at the step that uses $(-q;q)_k$; see
Section~\ref{sec:controls}.

\subsection*{Status of the claims}
Theorems~\ref{thm:sigma} and~\ref{thm:f} are proved below. The proofs cite three classical identities: the
$q$-binomial theorem \eqref{eq:qbinom}, the $q$-Chu--Vandermonde sum \eqref{eq:qcv} (used only for $f$), and Fine's
transformation \eqref{eq:fine}. The proof of $\sigma=1+qG(-q)$ is given in full. Statements marked
\emph{numerical} are computations, not proofs; all are reproducible from the ancillary files
(Section~\ref{sec:computations}). Numerically both exponents appear to be $2$ (Remark~\ref{rem:cf}).

\subsection*{Organisation}
Section~\ref{sec:prelim} collects notation and tools. Sections~\ref{sec:sigma} and~\ref{sec:f} prove
Theorems~\ref{thm:sigma} and~\ref{thm:f}. Section~\ref{sec:controls} contains the controls and remarks, and
Section~\ref{sec:computations} lists the computations.

\section{Preliminaries}\label{sec:prelim}

Throughout, $b\ge2$ is an integer and $q=1/b\in(0,\tfrac12]$. Identities between polynomials hold in $\ZZ[q]$ or
$\ZZ[q][z]$; ``at $q=1/b$'' refers to real values. The Gaussian binomial coefficient is
$\qb nj=\qb nj_q=(q;q)_n/((q;q)_j(q;q)_{n-j})\in\ZZ[q]$, and $\Phi_d$ is the $d$-th cyclotomic polynomial. For even
$d$ and $k\ge0$ put
\[
\nu_d(k)=\#\{1\le i\le k:\ i\equiv d/2\pmod d\}=\Bigl\lfloor\frac{k+d/2}{d}\Bigr\rfloor .
\]

\subsection{Elementary bounds}
Let $c_0=(\tfrac12;\tfrac12)_\infty=0.288788\ldots$ and $c_1=(-\tfrac12;\tfrac12)_\infty=2.384231\ldots$. For
$0<q\le\frac12$ and all $n\ge j\ge0$,
\begin{equation}\label{eq:elem}
(q;q)_n\in[c_0,1],\qquad(-q;q)_n\in[1,c_1],\qquad0<\qb nj_q\le\frac1{(q;q)_\infty}\le\frac1{c_0}<3.47 .
\end{equation}
The last bound holds because $\qb nj_q$ is the generating function of partitions in a $j\times(n-j)$ box, whose
coefficients are bounded by those of $1/(q;q)_\infty$.

\subsection{Cyclotomic facts}
\begin{enumerate}
\item[(F1)] $1-q^i=-\prod_{d\mid i}\Phi_d(q)$, so $\Phi_d^{\lfloor n/d\rfloor}$ exactly divides $(q;q)_n$.
\item[(F2)] $1+q^i=\prod_{d\mid2i,\ d\nmid i}\Phi_d(q)$. For even $d$, $\Phi_d\mid1+q^i$ if and only if
$i\equiv d/2\pmod d$, and then with multiplicity one. Hence $\Phi_d^{\nu_d(k)}$ exactly divides $(-q;q)_k$, and every
product $\prod_{i=s+1}^{s+w}(1+q^i)$ over $w$ consecutive positive integers is divisible by
$\Phi_d^{\lfloor w/d\rfloor}$.
\item[(F3)] For $d\ge2$, $\Phi_d$ is palindromic, so $b^{\varphi(d)}\Phi_d(1/b)=\Phi_d(b)$; and
$\bigl|\log\Phi_d(b)-\varphi(d)\log b\bigr|\le\sum_{e\ge1}|\log(1-2^{-e})|=-\log c_0<1.25$.
\end{enumerate}
Since the $\Phi_d$ are distinct monic irreducible elements of the factorial ring $\ZZ[q]$, if $\Phi_d^{N_d}$ divides
$F\in\ZZ[q]$ for each $d$ in a finite set, then so does $g=\prod_d\Phi_d^{N_d}$ (all $d\ge2$). If moreover
$F=gu$ with $u\in\ZZ[q]$ and $\deg F\le D$, then by (F3)
\begin{equation}\label{eq:integrality}
b^DF(1/b)=b^{\deg g}g(1/b)\cdot b^{D-\deg g}u(1/b)=g(b)\cdot b^{D-\deg g}u(1/b),
\end{equation}
and $b^{D-\deg g}u(1/b)\in\ZZ$ because $\deg u\le D-\deg g$.

\subsection{Classical identities}
We use the $q$-binomial theorem \cite[(1.3.2)]{GR04}: for $|q|<1$, $|z|<1$,
\begin{equation}\label{eq:qbinom}
\sum_{n\ge0}\frac{(a;q)_n}{(q;q)_n}z^n=\frac{(az;q)_\infty}{(z;q)_\infty},
\end{equation}
and in particular
\[
\sum_{n\ge j}\qb nj z^n=\frac{z^j}{(z;q)_{j+1}},\qquad(x;q)_n=\sum_{i=0}^n\qb ni(-1)^iq^{\binom i2}x^i ;
\]
the first of these is the case $a=q^{j+1}$, and the second, a polynomial identity, is the terminating case $a=q^{-n}$,
$z=xq^n$ of \eqref{eq:qbinom}. For the mock theta function we also use the $q$-Chu--Vandermonde sum \cite[\S1.5]{GR04} in the form
\begin{equation}\label{eq:qcv}
(xy;p)_n=\sum_{j=0}^n\qb nj_py^j(x;p)_j(y;p)_{n-j},
\end{equation}
an identity in $\ZZ[p,x,y]$, which we apply with $p=1/q$.

\subsection{The standard lemma}
The following is the usual criterion, in the form of \cite{Kri26}; we include the proof.

\begin{lemma}\label{lem:standard}
Let $\xi\in\RR$. Let $X_n$ $(n\ge n_0)$ be a strictly increasing sequence of positive reals with $X_n\to\infty$ and
$X_{n+1}/X_n\to1$, and let $\alpha,\beta>0$. Suppose that there are integers $A_n,B_n$, $B_n\ne0$, such that
\begin{enumerate}
\item[(i)] $\log|B_n|\le(\alpha+o(1))X_n$;
\item[(ii)] $0<|B_n\xi-A_n|\le e^{-(\beta+o(1))X_n}$;
\item[(iii)] $A_n/B_n\ne A_{n+1}/B_{n+1}$ for all $n\ge n_0$.
\end{enumerate}
Then $\xi$ is irrational and $\mu(\xi)\le1+\alpha/\beta$.
\end{lemma}

\begin{proof}
Let $0<\varepsilon<\beta/2$. There is $n_1\ge n_0$ such that for $n\ge n_1$: $|B_n|\le e^{(\alpha+\varepsilon)X_n}$,
$|B_n\xi-A_n|\le e^{-(\beta-\varepsilon)X_n}$ and $X_{n+1}\le(1+\varepsilon)X_{n-1}$. Let $h/k$ be a rational number
with $k\ge1$ so large that $e^{-(\beta-\varepsilon)X_{n_1}}\ge1/(2k)$, and let $n>n_1$ be minimal with
$e^{-(\beta-\varepsilon)X_n}<1/(2k)$. Then $(\beta-\varepsilon)X_{n-1}\le\log(2k)$, and $|B_m\xi-A_m|<1/(2k)$ for
$m\in\{n,n+1\}$. By (iii) one of these $m$ has $A_m/B_m\ne h/k$, so
\[
1\le|A_mk-hB_m|=\bigl|k(A_m-B_m\xi)+B_m(k\xi-h)\bigr|<\tfrac12+|B_m||k\xi-h| ,
\]
that is, $|k\xi-h|>1/(2|B_m|)\ge\frac12e^{-(\alpha+\varepsilon)X_{n+1}}$. Since
$X_{n+1}\le(1+\varepsilon)X_{n-1}\le(1+\varepsilon)\log(2k)/(\beta-\varepsilon)$, we get
$|\xi-h/k|>\frac1{2k}(2k)^{-(\alpha+\varepsilon)(1+\varepsilon)/(\beta-\varepsilon)}$. In particular $\xi\ne h/k$
for all large $k$, so $\xi$ is irrational, and letting $\varepsilon\to0$ gives $\mu(\xi)\le1+\alpha/\beta$.
\end{proof}

\subsection{A totient sum}

\begin{lemma}\label{lem:E}
Let $E(x)=\sum_{d\ \mathrm{even},\,d\le x}\varphi(d)$. Then $E(x)=x^2/\pi^2+O(x\log(x+2))$ for $x\ge1$, with an
absolute implied constant.
\end{lemma}

\begin{proof}
From $\varphi(n)=\sum_{de=n}\mu(d)e$ we get $E(x)=\sum_{d\le x}\mu(d)\sum_{e\le x/d,\ 2\mid de}e$. For even $d$ the
inner sum is $(x/d)^2/2+O(x/d)$; for odd $d$ only even $e$ occur and it is $(x/d)^2/4+O(x/d)$. Now
$\sum_{d\ \mathrm{odd}}\mu(d)d^{-2}=\prod_{p>2}(1-p^{-2})=8/\pi^2$, and since $\mu(2d')=-\mu(d')$ for odd $d'$ and
$\mu(4m)=0$, $\sum_{d\ \mathrm{even}}\mu(d)d^{-2}=-\frac14\cdot\frac8{\pi^2}=-2/\pi^2$. The main term is therefore
$x^2\bigl(\frac12\cdot(-\frac2{\pi^2})+\frac14\cdot\frac8{\pi^2}\bigr)=x^2/\pi^2$. Completing the sums over $d$
costs $x^2\sum_{d>x}d^{-2}=O(x)$, and the error terms contribute $\sum_{d\le x}O(x/d)=O(x\log(x+2))$.
\end{proof}

\section{Ramanujan's \texorpdfstring{$\sigma(1/b)$}{sigma(1/b)}}\label{sec:sigma}

\subsection{The representation}
Let $G(z)=\sum_{n\ge0}(q;q)_nz^n\in\ZZ[q][[z]]$; at $q=1/b$ it converges for $|z|<1$.

\begin{lemma}\label{lem:rep}
$\sigma(q)=1+qG(-q)$ for $0<q<1$, and $(1-z)G(z)=1-qzG(qz)$, the first in $\ZZ[[q]]$ and for $0<q<1$, the second formally in $\ZZ[q][[z]]$ and for $|z|<1$.
\end{lemma}

The first identity is equivalent to the form of $\sigma$ given in \cite{ADH88},
\[
\sigma(q)=1+\sum_{n\ge0}(-1)^nq^{n+1}(q;q)_n ;
\]
we give a short proof.

\begin{proof}
The terminating case of \eqref{eq:qbinom} with $x=q$ gives
\[
(q;q)_n=\sum_{j}\qb nj(-1)^jq^{j(j+1)/2}.
\]
For $|z|<1$ the resulting double series for $G(z)$ converges absolutely: by the same identity with $x=-q$,
\[
\sum_n|z|^n\sum_j\qb njq^{j(j+1)/2}=\sum_n|z|^n(-q;q)_n\le\frac{c_1}{1-|z|}
\]
(with $c_1$ replaced by $(-q;q)_\infty$ for general $q$). Summing over $n$ first and using the second form of
\eqref{eq:qbinom},
\[
G(z)=\sum_{j\ge0}(-1)^jq^{j(j+1)/2}\frac{z^j}{(z;q)_{j+1}} .
\]
At $z=-q$ this gives $G(-q)=\sum_{j\ge0}q^{j(j+1)/2+j}/(-q;q)_{j+1}$. Since
$j(j+1)/2+j+1=(j+1)(j+2)/2$, we get $qG(-q)=\sum_{n\ge1}q^{n(n+1)/2}/(-q;q)_n=\sigma(q)-1$. The functional
equation follows by comparing coefficients of $z^n$: $(q;q)_n-(q;q)_{n-1}=-q^n(q;q)_{n-1}$.
\end{proof}

\subsection{Pad\'e approximants of \texorpdfstring{$G$}{G}}
For $M\ge1$ and $0\le j\le M$ put
\begin{equation}\label{eq:ej}
e_j=(-1)^j\qb Mjq^{\binom j2}(q^{M+2-j};q)_j,\qquad Q(z)=\sum_{j=0}^Me_jz^j,
\end{equation}
and $P(z)=\sum_{m=0}^Mp_mz^m$ with $p_m=\sum_{j\le m}e_j(q;q)_{m-j}$. Then $Q,P\in\ZZ[q][z]$.

\begin{proposition}\label{prop:padeG}
In $\ZZ[q][[z]]$,
\[
R(z):=Q(z)G(z)-P(z)=\sum_{m\ge2M+1}r_mz^m,
\]
where
\[
r_m=q^{M(M+1)}\frac{(q;q)_{m-M}(q;q)_{m-M-1}}{(q;q)_{m-2M-1}}\in\ZZ[q] .
\]
\end{proposition}

\begin{proof}
For $m\le M$ the coefficient of $z^m$ in $QG-P$ is $0$ by the definition of $p_m$. Let $m\ge M+1$ and $n=m-M-1$.
The coefficient is $S_m=\sum_je_j(q;q)_{m-j}$. Since $(q^{M+2-j};q)_j=(q;q)_{M+1}/(q;q)_{M+1-j}$ and
$(q;q)_{m-j}/(q;q)_{M+1-j}=(q^{M+2-j};q)_n$,
\[
S_m=(q;q)_{M+1}\sum_{j=0}^M(-1)^j\qb Mjq^{\binom j2}(q^{M+2}y_j;q)_n,\qquad y_j=q^{-j}.
\]
Expand $(q^{M+2}y_j;q)_n$ by the terminating case of \eqref{eq:qbinom} and use the same identity again in the form
$\sum_j(-1)^j\qb Mjq^{\binom j2}q^{-ij}=(q^{-i};q)_M$:
\[
S_m=(q;q)_{M+1}\sum_{i=0}^n\qb ni(-1)^iq^{\binom i2+(M+2)i}(q^{-i};q)_M .
\]
Since $(q^{-i};q)_M=0$ for $0\le i\le M-1$, we get $S_m=0$ if $n\le M-1$, that is, for $M<m\le2M$. For $i\ge M$,
$(q^{-i};q)_M=(-1)^Mq^{\binom M2-Mi}(q;q)_i/(q;q)_{i-M}$ and
$\qb ni(q;q)_i/(q;q)_{i-M}=\qb{n-M}{i-M}(q;q)_n/(q;q)_{n-M}$. Writing $i=M+t$ and $N=n-M$, the remaining sum over $t$ is
\[
q^{M(M+1)}\sum_t\qb Nt(-1)^tq^{\binom t2}q^{(M+2)t}=q^{M(M+1)}(q^{M+2};q)_N .
\]
Collecting,
\[
\begin{split}
S_m&=q^{M(M+1)}(q;q)_{M+1}(q^{M+2};q)_N\frac{(q;q)_n}{(q;q)_N}\\
&=q^{M(M+1)}\frac{(q;q)_{m-M}(q;q)_{m-M-1}}{(q;q)_{m-2M-1}}=r_m .
\end{split}
\]
Finally $r_m\in\ZZ[q]$ because $(q;q)_{m-M-1}/(q;q)_{m-2M-1}=(q^{m-2M};q)_M$.
\end{proof}

At $q=1/b$ all $r_m$ are positive, and for $m\ge2M+1$
\begin{equation}\label{eq:rratio}
\frac{r_{m+1}}{r_m}=\frac{(1-q^{m+1-M})(1-q^{m-M})}{1-q^{m-2M}}\in\Bigl(0,\frac1{1-q}\Bigr]\subset(0,2] .
\end{equation}

\subsection{Acceleration and the linear form}
Define $W_i,U_i,V_i\in\ZZ[q][z]$ by $W_0=1$, $U_0=0$, $V_0=1$ and
\[
W_{i+1}=q^{i+1}zW_i,\qquad U_{i+1}=W_i-(1-q^iz)U_i,\qquad V_{i+1}=-(1-q^iz)V_i .
\]

\begin{lemma}\label{lem:accel}
$W_k(z)G(q^kz)=U_k(z)+V_k(z)G(z)$ in $\ZZ[q][[z]]$ for every $k\ge0$.
\end{lemma}

\begin{proof}
Multiply the functional equation of Lemma~\ref{lem:rep} at $q^iz$ by $W_i$: $W_{i+1}G(q^{i+1}z)=
W_i-(1-q^iz)W_iG(q^iz)$. Insert the case $i$ of the claim and induct.
\end{proof}

Fix $k\ge0$ and put $\tilde B(z)=Q(q^kz)V_k(z)$ and $\tilde A(z)=W_k(z)P(q^kz)-Q(q^kz)U_k(z)$. By
Lemma~\ref{lem:accel} and Proposition~\ref{prop:padeG},
in $\ZZ[q][[z]]$ we have
\begin{equation}\label{eq:star}
\tilde B(z)G(z)-\tilde A(z)=Q(q^kz)W_k(z)G(q^kz)-W_k(z)P(q^kz)=W_k(z)R(q^kz).
\end{equation}
Now specialise $z=-q$, so that $q^kz=z_1:=-q^{k+1}$. We have
\[
W_k(-q)=(-1)^kq^{k(k+3)/2},\qquad V_k(-q)=(-1)^k(-q;q)_k ,
\]
and $\deg U_k(-q)\le(k-1)(k+2)/2$ for $k\ge1$, by induction from
$\deg U_{i+1}(-q)\le\max(i(i+3)/2,\,i+1+\deg U_i(-q))$. Put
\[
B=\tilde B(-q)=Q(z_1)V_k(-q),\qquad \hat A=B+q\tilde A(-q)\qquad(\in\ZZ[q]).
\]
At $q=1/b$ the identity \eqref{eq:star} specialises coefficientwise to an identity of power series in $z$ with real
coefficients, all of which converge for $|z|<1$; evaluating at $z=-q$ and using Lemma~\ref{lem:rep},
\begin{equation}\label{eq:linform}
\begin{split}
\Lambda:=B\sigma-\hat A&=B(\sigma-1)-q\tilde A(-q)\\
&=q\bigl(BG(-q)-\tilde A(-q)\bigr)=q\,W_k(-q)\,R(z_1)\qquad(q=1/b).
\end{split}
\end{equation}

\subsection{Degrees}

\begin{lemma}\label{lem:deg}
Let $D=D(M,k)=M(M+k+2)+k(k+3)/2+1$. Then $\deg B\le D$, $\deg\hat A\le D$ and $B(0)=\pm1$.
\end{lemma}

\begin{proof}
One computes $\deg e_j=j(M-j)+\binom j2+\bigl(j(M+1)-\binom j2\bigr)=j(2M+1-j)$. The $j$-th term of $Q(z_1)$ has
degree at most $j(2M+1-j)+(k+1)j=j(2M+k+2-j)$, which increases on $0\le j\le M$; hence $\deg Q(z_1)\le M(M+k+2)$, and
$\deg B\le M(M+k+2)+k(k+1)/2\le D-1$. The terms $j\ge1$ of $Q(z_1)$ have $q$-adic valuation at least $k+1$, so
$Q(z_1)(0)=e_0=1$ and $B(0)=(-1)^k$.

The $(j,m)$ term of $p_mz_1^m$ ($0\le j\le m\le M$) has degree at most $f(j)+(k+1)m$ with
$f(j)=j(2M+1-j)+(m-j)(m-j+1)/2$. Since $f(j+1)-f(j)=2M-j-m\ge0$, the maximum is at $j=m$, where the degree is
$m(2M+k+2-m)\le M(M+k+2)$. Adding $\deg W_k(-q)=k(k+3)/2$ gives $\deg W_k(-q)P(z_1)\le D-1$. Also
$\deg Q(z_1)U_k(-q)\le M(M+k+2)+k(k+3)/2=D-1$. Hence $\deg\tilde A(-q)\le D-1$ and $\deg\hat A\le D$.
\end{proof}

The bound $\deg\hat A=D$ is attained in all cases $M,k\le10$ (numerical, exact).

\subsection{The common factor}

\begin{lemma}\label{lem:Cprime}
For every even $d$, $\Phi_d^{N_d}$ divides both $B$ and $\hat A$ in $\ZZ[q]$, where
\[
N_d=\min\Bigl(\Bigl\lfloor\frac{M+1}d\Bigr\rfloor+\Bigl\lfloor\frac Md\Bigr\rfloor,\ \nu_d(k)\Bigr).
\]
\end{lemma}

\begin{proof}
Let $N=\lfloor(M+1)/d\rfloor+\lfloor M/d\rfloor$, which we may assume positive, and let $S=\ZZ[q]/(\Phi_d^N)$.
Reduction modulo $\Phi_d^N$ acts coefficientwise and is a ring homomorphism $\ZZ[q][[z]]\to S[[z]]$, restricting to
$\ZZ[q][z]\to S[z]$.

\emph{Step 1: the remainder vanishes in $S[[z]]$.} By (F1), the multiplicity of $\Phi_d$ in $r_m$ is
$\lfloor(m-M)/d\rfloor+\lfloor(m-M-1)/d\rfloor-\lfloor(m-2M-1)/d\rfloor$. With $t=m-2M-1\ge0$ and
$\lfloor(x+t)/d\rfloor\ge\lfloor x/d\rfloor+\lfloor t/d\rfloor$, this is at least
$\lfloor(M+1)/d\rfloor+\lfloor M/d\rfloor=N$. Hence $R\equiv0$ in $S[[z]]$, and so is $W_k(z)R(q^kz)$, whose
coefficients are multiples of the $r_m$.

\emph{Step 2: $G$ is a polynomial in $S[[z]]$.} By (F1), $\Phi_d^N\mid(q;q)_n$ for $n\ge Nd$. So $G\equiv
g:=\sum_{n<Nd}(q;q)_nz^n$ in $S[[z]]$.

\emph{Step 3: a polynomial congruence.} Reducing \eqref{eq:star} gives $\tilde A-\tilde Bg\equiv0$ in $S[[z]]$. The
left side is the image of a polynomial, and $S[z]\to S[[z]]$ is injective; hence $\tilde A\equiv\tilde Bg$ in
$S[z]$.

\emph{Step 4: substitution.} The two composites $\ZZ[q][z]\to\ZZ[q]\to S$ (substitute $z=-q$, then reduce) and
$\ZZ[q][z]\to S[z]\to S$ (reduce, then substitute $z=-q$) are ring homomorphisms that agree on $q$ and on $z$, so
they are equal. Hence $\tilde A(-q)\equiv\tilde B(-q)g(-q)\pmod{\Phi_d^N}$ in $\ZZ[q]$. (Truncating $G$ in Step~2 is
what makes this substitution legitimate: one cannot evaluate the power series $G$ at $-q$ inside $S$.)

\emph{Step 5.} $B=Q(z_1)\cdot(-1)^k(-q;q)_k$ is divisible by $\Phi_d^{\nu_d(k)}$ by (F2). By Step~4,
$\tilde A(-q)=Bg(-q)+\Phi_d^NF$ with $F\in\ZZ[q]$, so $\Phi_d^{N_d}$ divides $\tilde A(-q)$, hence also
$\hat A=B+q\tilde A(-q)$.
\end{proof}

Let $g_M(q)=\prod_{d\ \mathrm{even}}\Phi_d(q)^{N_d}$ (a finite product, since $N_d=0$ for $d>M+1$). By the remark
after (F3), $g_M$ divides $B$ and $\hat A$, so $\deg g_M\le\deg B\le D$, and by \eqref{eq:integrality}
\begin{equation}\label{eq:sigmaint}
\Bint_M:=\frac{b^DB(1/b)}{g_M(b)}\in\ZZ,\qquad\Aint_M:=\frac{b^D\hat A(1/b)}{g_M(b)}\in\ZZ,
\end{equation}
and $\Bint_M\sigma(1/b)-\Aint_M=b^D\Lambda/g_M(b)$.

\emph{Numerically}, the polynomial $\gcd(B,\hat A)$ equals $g_M$ in all $94$ cases with $M\le12$ and
$k\in\{0,1,2,3,M/2,M,3M/2,2M,3M\}$, and in every row with $N_d>0$ the minimum of the multiplicities of $\Phi_d$ in
$B$ and $\hat A$ is exactly $N_d$ (exact computation, \path{anc/ref_1/}). So Lemma~\ref{lem:Cprime} is sharp in
these cases, and the polynomials have no further common factor.

\subsection{Analytic estimates}

\begin{lemma}\label{lem:analytic}
Let $q=1/b$, $M\ge1$ and $k\ge3$. Then
\begin{enumerate}
\item[(a)] $|Q(z_1)-1|\le1/(15c_0)<0.24$, so $|B(1/b)|\in[\frac12,4]$;
\item[(b)] $|\Lambda|=\theta q^E$ with $\theta\in[\frac78c_0^2,1]$ and $E=E(M,k)=M(M+1)+(k+1)(2M+1)+k(k+3)/2+1$;
in particular $\Lambda\ne0$, and $D-E=-(k+1)(M+1)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \eqref{eq:elem}, $|e_j|\le q^{\binom j2}/c_0$, since $(q^{M+2-j};q)_j\in(0,1]$. Hence
$|Q(z_1)-1|\le c_0^{-1}\sum_{j\ge1}q^{(k+1)j}\le c_0^{-1}q^{k+1}/(1-q^{k+1})\le1/(15c_0)$, using $q^{k+1}\le1/16$.
Then $|Q(z_1)|\in[0.76,1.24]$ and $|B(1/b)|=|Q(z_1)|(-q;q)_k\in[\frac12,1.24c_1]\subset[\frac12,4]$.

(b) $R(z_1)=\sum_{m\ge2M+1}r_m(-1)^mq^{(k+1)m}$ alternates, and by \eqref{eq:rratio} the ratio of consecutive terms
is at most $\varepsilon=2q^{k+1}\le1/8$. So the terms decrease and $|R(z_1)|\in[(1-\varepsilon)T,T]$ with
$T=r_{2M+1}q^{(k+1)(2M+1)}$. Since $r_{2M+1}=q^{M(M+1)}(q;q)_{M+1}(q;q)_M\in[c_0^2,1]\cdot q^{M(M+1)}$, the claim
follows from \eqref{eq:linform}. The identity $D-E=-(k+1)(M+1)$ is direct.
\end{proof}

\begin{lemma}\label{lem:distinct}
Let $k=k(M)$ be nondecreasing with $k(M)\ge3$ for $M\ge M_0$, and write $B_M,\hat A_M,\Lambda_M$ for the
corresponding quantities. Then $B_M\hat A_{M+1}-B_{M+1}\hat A_M\ne0$ at $q=1/b$ for all $M\ge M_0$, and hence
$\Aint_M/\Bint_M\ne\Aint_{M+1}/\Bint_{M+1}$.
\end{lemma}

\begin{proof}
Substituting $\hat A=B\sigma-\Lambda$ gives $\Delta_M:=B_M\hat A_{M+1}-B_{M+1}\hat A_M=B_{M+1}\Lambda_M-B_M\Lambda_{M+1}$.
Since $E$ increases in $k$, $E(M+1,k(M+1))-E(M,k(M))\ge2M+2k+4\ge2M+4$. By Lemma~\ref{lem:analytic},
$|\Delta_M|\ge\frac12\cdot\frac{c_0^2}2q^{E(M)}-4q^{E(M)+2M+4}>0$ as soon as $b^{2M+4}>16/c_0^2\approx191.9$, which
holds for $b\ge2$, $M\ge2$. Rescaling by the positive numbers $b^D/g_M(b)$ does not affect $\Delta_M\ne0$.
\end{proof}

\subsection{The size of the common factor}
For $\kappa>0$ define
\begin{equation}\label{eq:Ckappa}
C(\kappa)=\frac1{\pi^2}\sum_{n\ge1}\min\Bigl(\frac1{\lceil n/2\rceil},\frac\kappa{n-\frac12}\Bigr)^2 .
\end{equation}
Since $\sum_n\lceil n/2\rceil^{-2}=2\zeta(2)$, we have $C(\kappa)\le1/3$, with equality for $\kappa\ge2$. Since
$|\min(a,x)^2-\min(a,y)^2|\le|x^2-y^2|$ and $\sum_n(n-\frac12)^{-2}=\pi^2/2$,
\begin{equation}\label{eq:Clip}
|C(\kappa')-C(\kappa)|\le|\kappa'^2-\kappa^2|/2 .
\end{equation}

\begin{lemma}\label{lem:contentsize}
Fix $\kappa>0$ and let $k=\lfloor\kappa M\rfloor$. Then
$\log g_M(b)\ge C(\kappa)M^2\log b-O_\kappa(M\log^2M\cdot\log b)$, where the implied constant depends only on $\kappa$.
\end{lemma}

\begin{proof}
Since $\lfloor(M+1)/d\rfloor\ge\lfloor M/d\rfloor$, we have $N_d\ge h_d$, where
$h_d:=\min(2\lfloor M/d\rfloor,\nu_d(k))$. Now
$2\lfloor M/d\rfloor\ge n$ if and only if $d\le M/\lceil n/2\rceil$, and $\nu_d(k)\ge n$ if and only if
$d\le k/(n-\frac12)$. So $h_d\ge n$ if and only if
\[
d\le x_n:=\min\bigl(M/\lceil n/2\rceil,\,k/(n-\tfrac12)\bigr),
\]
and summing by levels,
\[
S_M:=\sum_{d\ \mathrm{even}}\varphi(d)N_d\ \ge\ \sum_{d\ \mathrm{even}}\varphi(d)h_d=\sum_{n\ge1}E(x_n).
\]
The $x_n$ are nonincreasing, $x_n\le2M/n$ and $x_n\le k/(n-\frac12)$; so $x_n\ge2$ only for
$n\le(k+1)/2$. By Lemma~\ref{lem:E},
\[
\sum_nE(x_n)\ge\frac1{\pi^2}\sum_{n\ge1}x_n^2-\frac1{\pi^2}\sum_{x_n<2}x_n^2-O\Bigl(\sum_{n\le(k+1)/2}x_n\log
x_n\Bigr).
\]
Here $\sum_{x_n<2}x_n^2\le\sum_n\min(4,4M^2/n^2,k^2/(n-\frac12)^2)=O(M+k)$ and
$\sum_{n\le(k+1)/2}x_n\log x_n\le\sum_{n\le k}(2M/n)\log(2M)=O(M\log^2M)$. Moreover
$\pi^{-2}\sum_nx_n^2=C(k/M)M^2\ge C(\kappa)M^2-\kappa M$ by \eqref{eq:Clip}, since
$\kappa^2-(k/M)^2\le2\kappa/M$. Hence $S_M\ge C(\kappa)M^2-O(M\log^2M)$. Finally, by (F3),
$\log g_M(b)=\sum_dN_d\log\Phi_d(b)\ge S_M\log b-1.25\sum_dN_d$, and $\sum_dN_d\le\sum_{d\le M+1}(2M+1)/d=
O(M\log M)$.
\end{proof}

The bound is asymptotically sharp: replacing $h_d$ by $N_d$ changes the levels only by $O(1)$, so $S_M=C(\kappa)M^2
+o(M^2)$. \emph{Numerically}, for $b=2$, $\kappa=3/2$ and $M\le60$, $\log_2g_M(2)\ge C(3/2)M^2$ in every case
(at $M=60$: $1117.0$ against $1091.8$), and $S_M/M^2$ decreases from above towards $C(3/2)$ (\path{anc/ref_2/}).

\subsection{Proof of Theorem~\ref{thm:sigma}}

\begin{theorem}\label{thm:sigmakappa}
For every $\kappa>0$ and every integer $b\ge2$, $\sigma(1/b)$ is irrational and
\[
\mu\bigl(\sigma(1/b)\bigr)\le m(\kappa):=\frac{1+2\kappa+\kappa^2/2}{\kappa+C(\kappa)} .
\]
\end{theorem}

\begin{proof}
Take $k=\lfloor\kappa M\rfloor$, $X_M=M^2\log b$, and the integers $\Bint_M,\Aint_M$ of \eqref{eq:sigmaint}. For
large $M$ we have $k\ge3$. By Lemmas~\ref{lem:deg}, \ref{lem:analytic}(a) and~\ref{lem:contentsize},
\[
\log|\Bint_M|=D\log b+\log|B(1/b)|-\log g_M(b)\le\bigl(1+\kappa+\tfrac{\kappa^2}2-C(\kappa)+o(1)\bigr)X_M ,
\]
since $D=(1+\kappa+\kappa^2/2)M^2+O(M)$; in particular $\Bint_M\ne0$. By \eqref{eq:sigmaint} and
Lemma~\ref{lem:analytic}(b), $0<|\Bint_M\sigma(1/b)-\Aint_M|=\theta b^{D-E}/g_M(b)\le
e^{-(\kappa+C(\kappa)+o(1))X_M}$, since $E-D=(k+1)(M+1)=\kappa M^2+O(M)$. Lemma~\ref{lem:distinct} gives hypothesis
(iii). Lemma~\ref{lem:standard} with $\alpha=1+\kappa+\kappa^2/2-C(\kappa)$ and $\beta=\kappa+C(\kappa)$ gives
$\mu\le1+\alpha/\beta=m(\kappa)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sigma}]
Take $\kappa=3/2$. The $n$ for which the first entry of the minimum in \eqref{eq:Ckappa} is the smaller one (that is,
$n-\frac12\le\frac32\lceil n/2\rceil$) are $n=1,2,3,5$; they contribute $1+1+\frac14+\frac19=\frac{85}{36}$. The
remaining $n$ are the even $n=2t$ with $t\ge2$ and the odd $n=2t-1$ with $t\ge4$, and
\[
\frac94\Bigl(\sum_{t\ge2}\frac1{(2t-\frac12)^2}+\sum_{t\ge4}\frac1{(2t-\frac32)^2}\Bigr)
=\frac9{16}\Bigl(\psi'\bigl(\tfrac74\bigr)+\psi'\bigl(\tfrac{13}4\bigr)\Bigr).
\]
So $C(3/2)=C_*$, and $m(3/2)=(1+3+9/8)/(3/2+C_*)=(41/8)/(3/2+C_*)$. Interval arithmetic gives
\begin{gather*}
C_*=0.3032852006606406735901376\pm5\cdot10^{-26},\\
m(3/2)=2.842035191173551447622500\pm10^{-24}.
\end{gather*}
\end{proof}

\begin{remark}[Choice of $\kappa$]\label{rem:kappa}
On $(0,2)$ the function $C$ is piecewise of the form $\alpha+\beta\kappa^2$, with breakpoints
$\kappa=2-\frac3{2t}$ and $\kappa=2-\frac1{2t}$ ($t\ge1$), where an odd or even $n$ changes branch. On each piece,
$m'(\kappa)=0$ is a quadratic equation, so minimising $m$ is a finite computation. On $(0,13/8]$ the piecewise minima
are $3.4$ on $(0,\frac12]$, $2.85547$ on $[\frac12,\frac54]$, and $2.842035$ on both $[\frac54,\frac32]$ and
$[\frac32,\frac{13}8]$, attained at $\kappa=3/2$; for $\kappa\ge13/8$, $C\le1/3$ gives
$m(\kappa)\ge(1+2\kappa+\kappa^2/2)/(\kappa+1/3)\ge2.8444$. So $\kappa=3/2$ is the global minimiser
(\path{anc/scripts/s_opt.py}, rechecked independently in \path{anc/ref_2/}). It is a kink of $C$, where both an odd
and an even $n$ switch branch; the one-sided slopes of $m$ are $-0.0063$ and $+0.230$. For example $\kappa=1$ gives
$C(1)=0.19604\ldots$ and $m(1)=2.926\ldots$.
\end{remark}

\section{The mock theta value \texorpdfstring{$f(1/b)$}{f(1/b)}}\label{sec:f}

\subsection{The representation}
Let $H(z)=\sum_{m\ge0}z^m/(-q;q)_m$, which converges for $|z|<1$. Comparing coefficients gives
\begin{equation}\label{eq:Hfe}
H(qz)=2-(1-z)H(z),
\end{equation}
formally and for $|z|<1$; this is Matala-aho's functional equation \cite[(7)]{MA08} at $c=-q$. We use Fine's
transformation \cite[(12.3)]{Fin88} (see also \cite[(4)]{MA08}): for $|q|<1$ and $|t|<1$,
\begin{equation}\label{eq:fine}
(1-t)\sum_{n\ge0}\frac{t^n}{(aq;q)_n}=\sum_{n\ge0}\frac{(at)^nq^{n^2}}{(aq;q)_n(tq;q)_n} .
\end{equation}

\begin{lemma}\label{lem:frep}
$f(q)=2-H(-q)$ for $0<q<1$.
\end{lemma}

\begin{proof}
Put $a=-1$ and $t=-x$ with $0<x<1$ in \eqref{eq:fine}:
$(1+x)H(-x)=\sum_nx^nq^{n^2}/((-q;q)_n(-xq;q)_n)$. On $x\in[0,1]$ the $n$-th term on the right is bounded by
$q^{n^2}$, so by the Weierstrass M-test the right side is continuous on $[0,1]$ and tends to
$\sum_nq^{n^2}/(-q;q)_n^2=f(q)$ as $x\to1^-$. By \eqref{eq:Hfe} at $z=-x$, $H(-qx)=2-(1+x)H(-x)$, and the left side
tends to $H(-q)$ because $-q$ lies inside the disc of convergence. Hence $H(-q)=2-f(q)$. This is a limit at the
boundary point $t=-1$ obtained from continuity and the M-test; no Abelian theorem is needed.
\end{proof}

As a check, $f(q)=2-H(-q)$ holds as an identity of formal power series in $q$ modulo $q^{400}$, and numerically to
within $2^{-13985}$ at $b=2,3,7,10$ (\path{anc/ref_3/}).

\subsection{Pad\'e approximants of \texorpdfstring{$H$}{H}}
For $n\ge1$ and $0\le j\le n$ put
\[
\epsilon_j=(-1)^j\qb njq^{\binom j2}(-q^{n+1};q)_{n-j},\qquad Q_n(z)=(-q;q)_n\sum_{j=0}^n\epsilon_jz^j,
\]
and $P_n(z)=\sum_{m=0}^np_mz^m$ with $p_m=\sum_{j\le m}\epsilon_j(-q^{m-j+1};q)_{n-m+j}$. These lie in $\ZZ[q][z]$.
They are Matala-aho's approximants \cite[Lemma~1]{MA08} up to normalisation; we re-derive them.

\begin{proposition}\label{prop:padeH}
In $\ZZ[q][[z]]$,
\[
R_n(z):=Q_n(z)H(z)-P_n(z)=\sum_{m\ge2n+1}s_mz^m,
\]
where
\[
s_m=q^{(3n^2+n)/2}\frac{(q;q)_{m-n-1}}{(q;q)_{m-2n-1}\,(-q^{n+1};q)_{m-n}} .
\]
\end{proposition}

\begin{proof}
Let $m\le n$. The coefficient of $z^m$ in $Q_nH$ is
\[
(-q;q)_n\sum_{j\le m}\frac{\epsilon_j}{(-q;q)_{m-j}}=\sum_{j\le m}\epsilon_j(-q^{m-j+1};q)_{n-m+j}=p_m .
\]
Now let $m\ge n$, so all $j\le n$ occur. Then
\[
\frac{(-q;q)_n}{(-q;q)_{m-j}}=\frac{(-q;q)_n}{(-q;q)_m}\prod_{i=m-j+1}^m(1+q^i)
=\frac{(-q;q)_n}{(-q;q)_m}(a;p)_j,
\]
where $p=1/q$ and $a=-q^m$,
so the coefficient of $z^m$ is $\frac{(-q;q)_n}{(-q;q)_m}\sum_j\epsilon_j(a;p)_j$.
Apply \eqref{eq:qcv} in base $p$ with $x=a$ and $y=\beta:=-q^{-n-1}$:
\[
(a\beta;p)_n=\sum_{j=0}^n\qb nj_p\beta^j(a;p)_j(\beta;p)_{n-j} .
\]
Using $\qb nj_p=q^{-j(n-j)}\qb nj_q$, $\beta^j=(-1)^jq^{-(n+1)j}$,
\[
(\beta;p)_{n-j}=q^{-\sum_{i=0}^{n-j-1}(n+1+i)}(-q^{n+1};q)_{n-j}
\]
and the identity
\[
-j(n-j)-(n+1)j-(n-j)(n+1)-\tfrac12(n-j)(n-j-1)=\tbinom j2-\tfrac12(3n^2+n),
\]
we find $\qb nj_p\beta^j(\beta;p)_{n-j}=q^{-(3n^2+n)/2}\epsilon_j$. Since $a\beta=q^{m-n-1}$,
\[
\sum_j\epsilon_j(a;p)_j=q^{(3n^2+n)/2}\prod_{s=n+1}^{2n}(1-q^{m-s}) .
\]
This vanishes for $n<m\le2n$. For $m\ge2n+1$ the product equals $(q;q)_{m-n-1}/(q;q)_{m-2n-1}$, and
the claim follows from $(-q;q)_m/(-q;q)_n=(-q^{n+1};q)_{m-n}$.
\end{proof}

For each $n\le10$ the formula is also confirmed without \eqref{eq:qcv}: for $m\ge n$ the coefficient of $z^m$ in
$(-q;q)_m(Q_nH-P_n)$ is a polynomial of degree $n$ in $q^m$, and it was checked exactly at $n+14$ values of $m$
(\path{anc/ref_3/}). At $q=1/b$ all $s_m$ are positive, and
$s_{m+1}/s_m=(1-q^{m-n})/((1-q^{m-2n})(1+q^{m+1}))\in(0,2]$.

\subsection{Acceleration, the linear form and degrees}
Let $z_i=-q^{i+1}$. By \eqref{eq:Hfe} at $z=z_i$, $H(z_{i+1})=2-(1+q^{i+1})H(z_i)$; hence
$H(z_k)=u_k+v_kH(-q)$ with
\[
v_k=(-1)^k(-q;q)_k,\qquad u_0=0,\quad u_{i+1}=2-(1+q^{i+1})u_i ,
\]
so $\deg u_k=k(k+1)/2-1$ for $k\ge1$. Following Matala-aho we take $k=n$ and put
\[
B^f=Q_n(z_n)v_n,\qquad \hat A^f=2Q_n(z_n)v_n-P_n(z_n)+Q_n(z_n)u_n\qquad(\in\ZZ[q]).
\]
From $Q_n(z_n)(u_n+v_nH(-q))-P_n(z_n)=R_n(z_n)$ and Lemma~\ref{lem:frep}, at $q=1/b$,
\begin{equation}\label{eq:flinform}
\Lambda^f:=B^ff-\hat A^f=-R_n(z_n).
\end{equation}

\begin{lemma}\label{lem:fdeg}
$\deg B^f,\deg\hat A^f\le D_f:=(5n^2+3n)/2$.
\end{lemma}

\begin{proof}
The identity $\deg\epsilon_j+(n+1)j=(3n^2+n)/2$ holds for every $j$, so $\deg Q_n(z_n)\le n(n+1)/2+(3n^2+n)/2=
2n^2+n$. By the window form \eqref{eq:window} below, the $(j,m)$ term of $p_mz_n^m$ has degree exactly
$2n^2+n+(n+1)u-u(u+1)/2$ with $u=m-j\in[0,n]$, which is at most $2n^2+n+n(n+1)/2=D_f$. Adding
$\deg v_n=n(n+1)/2$, or $\deg u_n<n(n+1)/2$, to $\deg Q_n(z_n)$ gives the claim.
\end{proof}

This is Matala-aho's degree bound \cite[Lemma~2]{MA08} up to his extra factor $q^n$; numerically,
$\deg B^f=\deg\hat A^f=D_f$ for all $n\le26$.

\subsection{Remainder and nonvanishing}

\begin{lemma}\label{lem:fanalytic}
Let $q=1/b$. Then $|\Lambda^f|=\theta_fq^{E_f}$ with $\theta_f\in[c_0/(2c_1),1]$ and
$E_f=(3n^2+n)/2+(n+1)(2n+1)=(7n^2+7n+2)/2$; so $D_f-E_f=-(n+1)^2$. For $n\ge5$, $|B^f(1/b)|\in[\frac12,17]$ and
$B^f_n\hat A^f_{n+1}-B^f_{n+1}\hat A^f_n\ne0$.
\end{lemma}

\begin{proof}
$R_n(z_n)=\sum_{m\ge2n+1}s_m(-1)^mq^{(n+1)m}$ alternates with ratio at most $2q^{n+1}\le\frac12$, so
$|R_n(z_n)|\in[\frac12T,T]$ with $T=s_{2n+1}q^{(n+1)(2n+1)}$, and
$s_{2n+1}=q^{(3n^2+n)/2}(q;q)_n/(-q^{n+1};q)_{n+1}\in[c_0/c_1,1]\cdot q^{(3n^2+n)/2}$ by \eqref{eq:elem}.

Next, $Q_n(z_n)/(-q;q)_n=\epsilon_0+\sum_{j\ge1}\epsilon_jz_n^j$ with $\epsilon_0=(-q^{n+1};q)_n\in[1,c_1]$ and
$|\epsilon_j|\le(c_1/c_0)q^{\binom j2}$, so $|\sum_{j\ge1}\epsilon_jz_n^j|\le(c_1/c_0)\cdot2q^{n+1}\le0.26$ for
$n\ge5$. Hence $|B^f(1/b)|=(-q;q)_n^2|Q_n(z_n)/(-q;q)_n|\in[\frac12,c_1^2(c_1+\frac12)]\subset[\frac12,17]$.

Finally, as in Lemma~\ref{lem:distinct}, $\Delta_n=B^f_{n+1}\Lambda^f_n-B^f_n\Lambda^f_{n+1}$ and
$E_f(n+1)-E_f(n)=7n+7$, so $|\Delta_n|\ge\frac12\cdot\frac{c_0}{2c_1}q^{E_f(n)}-17q^{E_f(n)+7n+7}>0$, since
$b^{7n+7}\ge2^{42}>561$.
\end{proof}

These are Matala-aho's Lemmas~4 and~5 \cite{MA08} in explicit form. \emph{Numerically}, $\theta_f\to0.2888$ for
$b=2$ and $\theta_f\to0.5601$ for $b=3$ (so $\log_2\theta_f\approx-1.79$ and $-0.836$), and $\Delta_n\ne0$ for all
$1\le n\le25$ at $b=2,3$ (exact).

\subsection{The common factor}

\begin{lemma}[Window lemma]\label{lem:window}
Let $G_n(q)=\prod_{d\ \mathrm{even}\le n}\Phi_d(q)^{\lfloor n/d\rfloor}$. Then $G_n$ divides every $z$-coefficient of
$Q_n$ and of $P_n$, and hence divides $B^f$ and $\hat A^f$.
\end{lemma}

\begin{proof}
For $j\le m\le n$,
\begin{equation}\label{eq:window}
\epsilon_j(-q^{m-j+1};q)_{n-m+j}=(-1)^j\qb njq^{\binom j2}\prod_{i=m-j+1}^{2n-j}(1+q^i),
\end{equation}
because the windows $[m-j+1,n]$ and $[n+1,2n-j]$ join. This window has $2n-m\ge n$ consecutive exponents, so by
(F2) it is divisible by $\Phi_d^{\lfloor n/d\rfloor}$ for every even $d$; hence $G_n\mid p_m$. Every coefficient of
$Q_n$ contains $(-q;q)_n$, the window $[1,n]$. Since $z_n\in\ZZ[q]$, $G_n$ divides $Q_n(z_n)$ and $P_n(z_n)$, hence
$B^f$ and $\hat A^f$.
\end{proof}

\begin{lemma}\label{lem:Gsize}
$\log G_n(b)=\frac{n^2}6\log b+O(n\log b)$, with an absolute implied constant.
\end{lemma}

\begin{proof}
For $m\ge1$ let $m'$ be the odd part of $m$. The even divisors of $m$ are the divisors of $m$ that do not divide $m'$,
so $\prod_{d\mid m,\ d\ \mathrm{even}}\Phi_d(b)=(b^m-1)/(b^{m'}-1)$. Hence
\[
\begin{split}
\log G_n(b)&=\sum_{d\ \mathrm{even}\le n}\Bigl\lfloor\frac nd\Bigr\rfloor\log\Phi_d(b)
=\sum_{m\le n}\bigl(\log(b^m-1)-\log(b^{m'}-1)\bigr)\\
&=\log b\sum_{m\le n}(m-m')+O(n),
\end{split}
\]
using $|\log(b^m-1)-m\log b|\le\log2$. Now $\sum_{m\le n}m=n^2/2+O(n)$, and grouping by the $2$-adic valuation,
\[
\sum_{m\le n}m'=\sum_{l\ge0}\ \sum_{r\le n/2^l,\ r\ \mathrm{odd}}r=\sum_{l:\,2^l\le n}\Bigl(\frac{n^2}{4^{l+1}}
+O\bigl(\tfrac n{2^l}+1\bigr)\Bigr)=\frac{n^2}3+O(n).
\]
So $\sum_{m\le n}(m-m')=n^2/6+O(n)$.
\end{proof}

\emph{Numerically}, $(\log_bG_n(b)-n^2/6)/n\in[-0.05,0.75]$ for $n\le200$, and for $b=2$ the integer
$\gcd$ of $b^{D_f}B^f(1/b)$ and $b^{D_f}\hat A^f(1/b)$ is exactly $G_n(2)$ for all $n\le60$; the polynomial
$\gcd(B^f,\hat A^f)$ equals $G_n$ for $n\le20$.

\subsection{Proof of Theorem~\ref{thm:f}}
By Lemma~\ref{lem:window} and \eqref{eq:integrality}, the numbers
$\Bint^f_n=b^{D_f}B^f(1/b)/G_n(b)$ and $\Aint^f_n=b^{D_f}\hat A^f(1/b)/G_n(b)$ are integers. Take $X_n=n^2\log b$. By Lemmas~\ref{lem:fdeg},
\ref{lem:fanalytic} and~\ref{lem:Gsize},
\[
\log|\Bint^f_n|\le\bigl(\tfrac52-\tfrac16+o(1)\bigr)X_n=\bigl(\tfrac73+o(1)\bigr)X_n,
\]
and by \eqref{eq:flinform},
$0<|\Bint^f_nf(1/b)-\Aint^f_n|=\theta_fb^{D_f-E_f}/G_n(b)\le e^{-(1+\frac16+o(1))X_n}=e^{-(\frac76+o(1))X_n}$.
Lemma~\ref{lem:fanalytic} gives hypothesis (iii) for $n\ge5$. Lemma~\ref{lem:standard} gives
$\mu(f(1/b))\le1+(7/3)/(7/6)=3$. \qed

\section{Controls and remarks}\label{sec:controls}

\begin{remark}[Content switched off]\label{rem:control}
Without dividing by $G_n(b)$, the proof of Theorem~\ref{thm:f} has $\alpha=5/2$ and $\beta=1$ and gives
$1+5/2=7/2$, which is exactly Matala-aho's bound \cite{MA08}. Without dividing by $g_M(b)$, the proof of
Theorem~\ref{thm:sigmakappa} gives $m_0(\kappa)=(1+2\kappa+\kappa^2/2)/\kappa$, whose minimum is $2+\sqrt2=3.4142\ldots$
at $\kappa=\sqrt2$. So all of the improvement comes from the common factors.
\end{remark}

\begin{remark}[Planted rational numbers]
Lemmas~\ref{lem:Cprime} and~\ref{lem:window} depend only on the functions $G$ and $H$, not on the value being
approximated. Replacing $\sigma(1/2)$ by a rational truncation $S$ of its series (denominator $2^{44}$), the
integers $b^DB(1/b)$ and $b^D\hat A(1/b)$ for $\kappa=3/2$, divided by their greatest common divisor (again denoted $\Bint_M,\Aint_M$), satisfy $\log_2|2^{44}(\Bint_MS-\Aint_M)|\approx\log_2|\Bint_M|$, for example $1114$ against $1138$ at
$M=18$: the argument fails at hypothesis (ii) of Lemma~\ref{lem:standard}, because \eqref{eq:linform} no longer
holds. The same happens for $f(1/2)$ against a truncation with denominator $2^{157}$: the linear forms decrease up to
$n=6$ and grow like $|\Bint^f_n|$ from $n=7$ on.
\end{remark}

\begin{remark}[Odd $d$]
Steps 1--4 of the proof of Lemma~\ref{lem:Cprime} hold for odd $d$ as well, and the congruence of Step~4 is tight in
all $316$ cases checked ($M\le10$, all $d\le2M+2$). The argument fails at Step~5, as it must: $(-q;q)_k$ has no
factor $\Phi_d$ with $d$ odd. In agreement with this, $\gcd(B,\hat A)$ has no cyclotomic factor of odd index in any of
the $94$ cases of the numerical check above.
\end{remark}

\begin{remark}[Sharper constants]
Several constants above are not optimal, and the following true improvements do not change the exponents. In
Lemma~\ref{lem:analytic} the proof also works for $k=2$ (then $|Q(z_1)-1|\le1/(7c_0)<0.5$ and $\varepsilon\le1/4$),
but not for $k=1$. In Lemma~\ref{lem:distinct} the exponent gap is at least $2M+2k+4$. Numerically, $\theta\to0.0835$
for $b=2$, close to $c_0^2$, and $\theta\to0.3137$ for $b=3$.
\end{remark}

\begin{remark}[No Heine form of $f$ of the type used for $\sigma$; numerical]\label{rem:heine}
The common factor for $\sigma$ depends on the acceleration parameter because $G$ has coefficients $(q;q)_n$, which
vanish modulo $\Phi_d^N$ for large $n$. For $f$ the route through $H$ gives only the $\kappa$-independent factor $G_n$,
and $\lambda=\kappa=1$ is optimal on that route (numerical grid, \path{anc/scripts/f_grid.py}). We searched for a
representation $f=U+VX$ with $U,V\in\QQ(q)$ of numerator and denominator degree at most $6$ and
$X=\sum_nc_n(q)w^n$, where $c_n$ is one of $(\pm q;q)_n$, $(\pm q;q^2)_n$, $(\pm q^2;q^2)_n$, $(\pm q^2;q)_n$,
$(-1;q)_n/2$ and $w\in\{\pm q,\pm q^2,\pm q^3\}$, by computing the kernel of the corresponding linear system on power
series to order $q^{160}$. None of the $54$ families gives a relation. As a positive control, the same test finds
$\sigma=1+q\sum_n(q;q)_n(-q)^n$ (\path{anc/scripts/f_heine_search.py}, \path{anc/scripts/f_heine_poscontrol.py}).
This is evidence, not proof, that no such representation exists.
\end{remark}

\begin{remark}[Numerical exponents]\label{rem:cf}
At finite size the constructions do slightly better than the asymptotic bounds, because the finite common factors
exceed their limits: for $\sigma$ with $\kappa=3/2$ the exponent $1+\log|\Bint_M|/(-\log|\Bint_M\sigma-\Aint_M|)$
is $2.809$ at $M=48$ ($b=2$) and $2.803$ at $M=36$ ($b=3$); for $f$ it is $2.946$ at $n=60$ ($b=2$). We also
computed the continued fractions of $\sigma(1/b)$ and $f(1/b)$ for $b=2,3$ exactly, about $117\,000$ partial
quotients each, up to denominators $q_n\approx2^{200000}$. The largest local exponent
$2+\log a_{n+1}/\log q_n$ is $2.29$, attained only for $q_n<2^{21}$; the geometric means of the partial quotients
are $2.67$--$2.69$ (Khinchin's constant is $2.685\ldots$), and $(\log q_n)/n$ is $1.183$--$1.187$ (L\'evy's constant
is $1.1866\ldots$). These data suggest, but of course do not prove, that $\mu(\sigma(1/b))=\mu(f(1/b))=2$.
\end{remark}

\begin{remark}[Questions]
The congruence argument of Lemma~\ref{lem:Cprime} applies whenever the auxiliary series has coefficients divisible by
growing powers of cyclotomic polynomials and the acceleration introduces factors $(-q;q)_k$ or similar. Natural next
cases are Matala-aho's family $\sum_ld^l/\prod_{j\le l}(1+d^jr+d^{2j}s)$ at other parameters, negative $b$, and
two-variable (Hermite--Pad\'e) versions for $f$ that might give a $\kappa$-dependent common factor.
\end{remark}

\section{Computations}\label{sec:computations}

All checks that feed a statement use exact integer or rational arithmetic (python-flint \texttt{fmpz\_poly},
\texttt{fmpq}) or Arb ball arithmetic; scripts run from inside their folders.
\begin{itemize}
\item \path{anc/scripts/proof_checks.py} (log \path{proof_checks.log}): degree bound and $B(0)=\pm1$
(Lemma~\ref{lem:deg}), the acceleration formulas, Proposition~\ref{prop:padeH}, Lemmas~\ref{lem:fdeg}
and~\ref{lem:window}, the first-term size of $\Lambda^f$, and the planted-rational control for $\sigma$.
\item \path{anc/scripts/s_opt.py}: the piecewise minimisation of $m(\kappa)$ and $C_*$ (Remark~\ref{rem:kappa});
\path{s_const.py}, \path{s_g.py}, \path{s_grid.py}, \path{s_model*.py}: the $\sigma$ construction and numerical
exponents; \path{f_ma.py}, \path{f_grid.py}: the $f$ construction; \path{verify*.py}: identity checks;
\path{cf.py}: continued fractions; \path{amv_omega.py}: the evaluation of the bound of \cite{AMV07};
\path{f_heine_*.py}: Remark~\ref{rem:heine}.
\item \path{anc/ref_1/}: Lemma~\ref{lem:Cprime} (exact multiplicities and $\gcd(B,\hat A)=g_M$, $94$ cases), its
Steps~4--5 for all $d$ ($316$ cases), and Lemma~\ref{lem:window} for $n\le20$.
\item \path{anc/ref_2/}: Lemma~\ref{lem:E}, the level-set identity, $C(3/2)$ and $m(3/2)$ in Arb, and the
minimisation over $\kappa$.
\item \path{anc/ref_3/}: the whole chain for $f$: Lemma~\ref{lem:frep} (formal and numerical), Proposition~\ref{prop:padeH}
for $n\le10$ without \eqref{eq:qcv}, degrees, remainder, nonvanishing, Lemmas~\ref{lem:window} and~\ref{lem:Gsize},
and the controls.
\item \path{anc/reproof/}: Lemma~\ref{lem:rep} (to $10^{-320}$), Proposition~\ref{prop:padeG} for $M\le10$,
Lemma~\ref{lem:accel}, Lemma~\ref{lem:deg} for $M,k\le10$, Lemmas~\ref{lem:analytic} and~\ref{lem:distinct}.
\end{itemize}
The folders \path{ref_1}, \path{ref_2}, \path{ref_3} and \path{reproof} were written independently of
\path{scripts}, from the statements alone.

\subsection*{Use of AI tools}
This work was carried out with substantial assistance from AI systems (Anthropic's Claude models), which were used to
search the literature, to develop and check the proofs, to run the numerical checks and to draft this text. The author
directed the project and is responsible for its content.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}